\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Factors with property (T) have only countably many ergodic crossed product decompositions},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\TT}{\mathbb T}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\vnt}{\mathbin{\overline{\otimes}}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}

\title{Factors with property (T) have only countably many\\ ergodic crossed product decompositions}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let \(M\) be a factor of type \(\II_1\) with separable predual and with property~(T). We show that, up to conjugacy by unitary elements of~\(M\), there are only countably many ways to write \(M\) as a crossed product \(P\rtimes\Lambda\) by an ergodic action of a countable group \(\Lambda\) on a finite von Neumann algebra~\(P\), and that for all but countably many \(t>0\) the amplification \(M^t\) cannot be written in this way at all. The crossed products can be twisted by \(2\)-cocycles with values in the circle. For group factors, \(P=\CC\), this is due to Popa, and for free actions on probability spaces it is due to Ioana. Here \(P\) need not be commutative, the action need not be free, and there is no condition on~\(\Lambda\).
For \(2\)-cocycles with values in the unitary group of \(P\) the statement is false. But for a given group \(\Lambda\) there are, up to conjugacy by unitary elements, only countably many regular subfactors \(P\) of \(M\) with trivial relative commutant whose normalizer modulo the unitary group of \(P\) is isomorphic to~\(\Lambda\).
The proof uses neither Cartan subalgebras nor orbit equivalence: property~(T) gives an equivariant bimodule over the two algebras~\(P\) whose index is less than~\(2\), and since the actions are ergodic, the index is~\(1\).
We also show, extending a theorem of Kawahigashi: if a group \(\Lambda\) with property~(T) acts on a factor \(P\) of type \(\II_1\) with separable predual, then for all but countably many \(t\) the cocycle action of \(\Lambda\) on \(P^t\) that this action induces cannot be perturbed by inner automorphisms to an ergodic action.
\end{abstract}

\section{Introduction}

The hyperfinite factor of type \(\II_1\) is the crossed product of every free ergodic action of an infinite countable amenable group on a probability space that preserves the measure \cite{Con76}. So it can be written as a crossed product in uncountably many essentially different ways. In this paper we show that a factor with property~(T) has only countably many decompositions of this kind, and that most of its amplifications have none.

Let \(M\) be a factor of type \(\II_1\) with separable predual. For \(0<t\le1\) the \emph{amplification} \(M^t\) is the factor \(pMp\) with a projection \(p\in M\) of trace~\(t\), and for \(t\le n\) one takes a projection of trace \(t/n\) in \(M\otimes M_n(\CC)\). Up to isomorphism \(M^t\) depends only on \(M\) and~\(t\). For a unitary element \(u\) of \(M^t\) let \([u]\) be its class in the quotient \(\cU(M^t)/\TT\) of the unitary group by the numbers of modulus~\(1\). This group acts on \(M^t\) by the inner automorphisms \(\Ad u\).

Let a countable group \(\Lambda\) act on a finite von Neumann algebra \(P\) by automorphisms \(\alpha_g\) that preserve a faithful normal tracial state, and let \(c\colon\Lambda\times\Lambda\to\TT\) be a \(2\)-cocycle. The \emph{twisted crossed product} \(P\rtimes_c\Lambda\) is generated by \(P\) and by unitary elements \(u_g\) with \(u_gau_g^*=\alpha_g(a)\) for \(a\in P\) and \(u_gu_h=c(g,h)u_{gh}\). Its trace extends the given one on \(P\) and vanishes on \(Pu_g\) for \(g\ne e\). If it is a factor of type~\(\II_1\), then its trace gives an invariant trace on \(P\), and so the assumption on the trace is no restriction. For \(P=\CC\) it is the twisted group algebra~\(L_c(\Lambda)\). The action is \emph{ergodic} if only the numbers in \(P\) are fixed by it.

An \emph{ergodic crossed product decomposition} of \(M^t\), for short an \emph{ergodic decomposition}, is a pair \((P,G)\) of a von Neumann subalgebra \(P\subseteq M^t\) and a subgroup \(G\subseteq\cU(M^t)/\TT\) with the following property: there is an isomorphism of a twisted crossed product by an ergodic action of a countable group \(\Lambda\) onto \(M^t\) that carries the algebra on which \(\Lambda\) acts onto \(P\) and the set \(\{[u_g]:g\in\Lambda\}\) onto~\(G\).

\begin{maintheorem}\label{thm:A}
Let \(M\) be a factor of type \(\II_1\) with separable predual and with property~\textup{(T)}. Then \(M^t\) has an ergodic crossed product decomposition for only countably many \(t>0\), and for every \(t>0\) the ergodic crossed product decompositions of \(M^t\) are countably many up to conjugacy by unitary elements of~\(M^t\).
\end{maintheorem}

So for all but countably many \(t\) the factor \(M^t\) is not isomorphic to \(L_c(\Lambda)\) for any countable group \(\Lambda\) and any \(2\)-cocycle~\(c\), and not isomorphic to \(P\rtimes_c\Lambda\) for any ergodic action of a countable group. All \(M^t\) have property~(T), and they form uncountably many isomorphism classes, because the fundamental group of \(M\) is countable \cite[Theorem~4.6.1]{Pop86}. Only countably many of them arise from ergodic actions of groups.

Theorem~\ref{thm:A} compares decompositions with different algebras~\(P\). For a given factor \(P\) and a given action a statement of this kind needs only property~(T) of the group. Let \(\alpha\) be an action of a countable group \(\Lambda\) on a factor \(P\) of type~\(\II_1\). For \(t>0\) it induces a \emph{cocycle action} \(\alpha^t\) of \(\Lambda\) on~\(P^t\): a family of automorphisms \(\alpha^t_g\) of \(P^t\) for which \(\alpha^t_g\alpha^t_h(\alpha^t_{gh})^{-1}\) is the inner automorphism that belongs to a \(2\)-cocycle with values in the unitary group of~\(P^t\); we recall the construction in Section~\ref{s:cocycle}. A \emph{perturbation} of \(\alpha^t\) is a family \((\Ad w_g\circ\alpha^t_g)_{g\in\Lambda}\) with unitary elements \(w_g\in P^t\). Whether a cocycle action has a perturbation that is an action is a basic question on group actions on factors, see \cite{Pop21}. For the amplifications Popa introduced the set \(S(\alpha)\) of all \(t>0\) for which \(\alpha^t\) has such a perturbation, and the set \(S_s(\alpha)\) of all \(t>0\) for which it has one that is weakly mixing \cite{Pop06b}. For example \(S(\alpha)\) contains no \(t<1\) if \(\alpha\) is a noncommutative Bernoulli action on the hyperfinite factor of a group that has an infinite subgroup with the relative property~(T) \cite[Theorem~3.2]{Pop21}.

\begin{maintheorem}\label{thm:B}
Let \(\alpha\) be an action of a group \(\Lambda\) with property~\textup{(T)} on a factor \(P\) of type \(\II_1\) with separable predual. Then for all but countably many \(t>0\) no perturbation of the cocycle action \(\alpha^t\) of \(\Lambda\) on \(P^t\) is an ergodic action of~\(\Lambda\). For every \(t>0\) the ergodic actions of \(\Lambda\) that are perturbations of \(\alpha^t\) are countably many up to conjugacy by inner automorphisms of~\(P^t\).
\end{maintheorem}

For \(t=1\) and perturbations by \(1\)-cocycles this is a theorem of Kawahigashi \cite[Theorem~7]{Kaw91}, and we extend his proof. Since weakly mixing actions are ergodic, the set \(S_s(\alpha)\) is countable for every \(\alpha\) as in Theorem~\ref{thm:B}. If \(\alpha\) is ergodic, then its fundamental group in the sense of Popa, the group of all \(t>0\) for which \(\alpha\) is conjugate to a perturbation of \(\alpha^t\), is countable too. For outer ergodic actions on the hyperfinite factor of groups with infinite conjugacy classes for which \(H^2(\Lambda,\TT)\) is countable this was shown by Bisch, Nicoara and Popa \cite[Remark~1.14 and Lemma~1.15]{BNP07}. The word ``ergodic'' cannot be omitted in Theorem~\ref{thm:B}: if \(\alpha\) is a Connes--St\o rmer Bernoulli action of \(\Lambda\) whose weights are not all equal, then \(S(\alpha)\) contains all \(t>0\) by a theorem of Popa \cite{Pop06b}, see also \cite[Remark~10.5]{Vae07}.

An example for Theorem~\ref{thm:A} in which \(P\) is a factor of type \(\II_1\) is the action of \(\mathrm{SL}_3(\ZZ)\) by conjugation on the kernel \(N\) of the homomorphism \(\mathrm{EL}_3(\ZZ[x])\to\mathrm{SL}_3(\ZZ)\) that replaces \(x\) by~\(0\). The action on \(P=L(N)\) is free and ergodic, and the crossed product is the factor of \(\mathrm{EL}_3(\ZZ[x])\), a group with property~(T) by a theorem of Ershov and Jaikin-Zapirain \cite{EJ10}, see Example~\ref{x:polynomials}.

\emph{What was known.} For group factors, \(P=\CC\) and \(c=1\), Theorem~\ref{thm:A} is due to Popa, who showed that Connes's rigidity conjecture and its strong form hold up to countable classes \cite[Section~4]{Pop07}. The conjecture says that groups with property~(T) and infinite conjugacy classes are isomorphic if their factors are. It is true if one of the two groups is commensurable with a lattice in a product of simple groups with property~(T) over local fields of characteristic zero \cite[Theorem~1.2]{OAI26}. But in general it is false, as was shown by OpenAI \cite[Chapter~4]{OAI26b} and, independently and at the same time, by Zhou \cite{Zho26}. OpenAI has infinitely many such groups that are pairwise not isomorphic and have isomorphic factors \cite[Chapter~4, Theorem~1.2]{OAI26b}. So in the second statement of Theorem~\ref{thm:A} one cannot replace ``countably many'' by ``finitely many'', not even for \(P=\CC\) and \(c=1\). Popa combined a separability argument that goes back to Connes \cite{Con80} with Shalom's theorem that every group with property~(T) is a quotient of a finitely presented group with property~(T). In particular the first statement holds for the factors with property~(T) and trivial fundamental group of Chifan, Das, Houdayer and Khan, who call it very plausible \cite[after Corollary~C]{CDHK24}. Ioana, Popa and Vaes proved the conjecture up to countable classes without Shalom's theorem \cite[Proposition~3.5]{IPV13}. Ioana gave another proof of the first statement for group factors, and he proved Theorem~\ref{thm:A} for free ergodic actions on probability spaces that preserve the measure, \(P=L^\infty(X)\) and \(c=1\) \cite[Theorem~10.7]{Ioa11}. He counts the actions up to conjugacy. This is the same as counting the decompositions up to conjugacy by unitary elements, because the group of outer automorphisms of \(M\) is countable \cite[Theorem~4.1.4]{Pop86}. New in Theorem~\ref{thm:A}, as far as we know, are the actions on noncommutative algebras, the actions that are not free, and the \(2\)-cocycles. For twisted group factors of groups with infinite conjugacy classes Ioana's proof for group factors also works, with the embedding \(u_g\mapsto u_g\otimes u_g\otimes\overline{u_g}\) of \cite[Lemma~10.9]{Ioa11}. For free actions on probability spaces he shows, with a theorem of Popa on Cartan subalgebras, that two of the algebras \(L^\infty(X)\) are conjugate by a unitary element, and then he uses results on orbit equivalence. For free actions with \(c=1\) of groups with infinite conjugacy classes on factors of type \(\II_1\) one can argue in the same way, with a theorem of Ioana, Peterson and Popa on the conjugacy of regular subfactors \cite[Lemma~8.4]{IPP08} and with Theorem~\ref{thm:B}. For other algebras \(P\) we do not know a theorem on conjugacy of this kind, and our proof is different.

For some groups \(G\) with property~(T) one knows more: Chifan, Ioana, Osin and Sun have groups for which \(L(G)^t\) is a group factor only for \(t=1\) \cite[Theorem~1.3]{CIOS23}; for twisted group factors see \cite[Theorem~F]{CFQOT25}, and for \(\mathrm{SL}_3(\ZZ)\) and the other groups that are commensurable with lattices as above see \cite[Theorem~1.2]{OAI26}. There are also factors no amplification of which is a twisted group factor \cite[Theorem~B]{DV25}, and factors no amplification of which is a twisted crossed product by an infinite group \cite[Corollary~C]{FQIT26}. The first results of this kind say that a factor has a countable fundamental group. Connes proved this for the factors of groups with property~(T) and infinite conjugacy classes \cite{Con80}, Gefter, Golodets and Nessonov for all factors that contain a subfactor with property~(T) and trivial relative commutant, in particular for the crossed products by ergodic actions of such groups on finite von Neumann algebras \cite{GGN85}, and Popa for all factors that contain a subfactor with property~(T) and finite-dimensional relative commutant \cite[Theorem~4.6.1]{Pop86}. For an ergodic equivalence relation \(\cR\) of type \(\II_1\) with property~(T) Ioana proved that only countably many amplifications \(\cR^t\) are orbit relations of free actions \cite[Theorem~5.9]{Ioa11a}.

\emph{The idea of the proof.} Let \(M^t=P\rtimes_c\Lambda\) and \(M^{t'}=Q\rtimes_{c'}\Lambda'\) be two of uncountably many decompositions. By Shalom's theorem and by separability we can assume that \(\Lambda=\Lambda'\) and that the unitary elements \(u_g\) and \(u_g'\) are close to each other for \(g\) in a set of generators. Property~(T) of \(\Lambda\) gives a vector \(\xi_0\in L^2\) near to \(1\) and numbers \(\chi(g)\) with \(u_g\xi_0=\chi(g)\xi_0u_g'\). Property~(T) of \(M\) gives an element that intertwines the embeddings \(au_g\mapsto au_g\otimes\lambda(g)\) of the two crossed products. These are the dual coactions, which are known from the duality theory of crossed products. Popa and Vaes used them to study decompositions of factors as crossed products \cite[proof of Lemma~3.2]{PV10b}, and Ioana compared two of them by means of property~(T) \cite[Section~10]{Ioa11}. With this element we find a \(P\)-\(Q\)-bimodule \(\mathcal K\) in \(L^2\) on which \(\Lambda\) acts, whose dimensions over \(P\) and over \(Q\) are near to~\(1\), and in which \(\xi_0\) has a component \(\xi\ne0\). Since the actions of \(\Lambda\) are ergodic, the product of the two dimensions would be at least \(2\) if \(\xi\) did not generate \(\mathcal K\) over \(P\) and over~\(Q\). So \(P\xi\) and \(\xi Q\) have the same closure, and this makes \(\xi\) a multiple of a unitary element that conjugates the two decompositions. For Theorem~\ref{thm:B} property~(T) of \(\Lambda\) is enough, because there \(P\) is fixed and \(\xi_0\) can be found in~\(L^2(P)\).

\emph{The hypotheses.} The action has to be ergodic: if \(P\) and \(L(\Lambda)\) are factors with property~(T), then so is \(M=P\vnt L(\Lambda)\), and \(M^t\cong P^t\vnt L(\Lambda)\) is the crossed product by a trivial action of \(\Lambda\) for every \(t>0\). If we only assume that the algebra of the elements of \(P\) that are fixed by \(\Lambda\) is finite-dimensional, then its minimal projections cut \(M^t\) into finitely many corners with ergodic decompositions, and so the first statement of Theorem~\ref{thm:A} still holds. The \(2\)-cocycles must have values in the circle and not in the unitary group of~\(P\). For let \(G\) be an infinite torsion-free hyperbolic group with property~(T). For every normal subgroup \(N\ne\{1\}\) the factor \(L(G)\) is the crossed product of the factor \(L(N)\) by a cocycle action of \(G/N\), and \(L(N)'\cap L(G)=\CC\), because the centralizers of the elements \(g\ne1\) of \(G\) are cyclic and \(N\) is not virtually cyclic. By a theorem of Gromov and Olshanskii uncountably many of the quotients \(G/N\) are pairwise nonisomorphic \cite[Theorem~1]{Oza04}. If the quotient group is given, then there are only countably many such subfactors up to conjugacy, see Proposition~\ref{p:regular}.

Property~(T) of \(M\) cannot be replaced by property~(T) of~\(\Lambda\): there are free ergodic actions of groups with property~(T) on probability spaces for which \(L^\infty(X)\rtimes\Lambda\) absorbs the hyperfinite factor and so is isomorphic to all its amplifications \cite[Theorem~6.4]{PV10}. It cannot be replaced by fullness either. The factor \(L(\mathbb F_\infty)\) of the free group with infinitely many generators is full, by a theorem of R\u adulescu it is isomorphic to all its amplifications \cite{Rad92}, and by a theorem of Dykema it is isomorphic to \(L(\Lambda)\) for the free product \(\Lambda\) of every infinite sequence of nontrivial amenable groups \cite[Corollary~5.4]{Dyk93}. So all its amplifications have uncountably many ergodic decompositions with \(P=\CC\), even with pairwise nonisomorphic groups~\(\Lambda\): take the free products of infinitely many copies of the groups \(\ZZ/p\ZZ\) with \(p\) in a given set of primes. For decompositions as a tensor product fullness is enough: Isono and Marrakchi proved that a full factor with separable predual has only countably many of them up to stable unitary conjugacy \cite[Theorem~A]{IM22}. The set of the \(t\) in Theorem~\ref{thm:A} is empty or infinite. For if \(M^t=P\rtimes_c\Lambda\) and \(k\) is a natural number, then \(M^{kt}=M_k(\CC)\otimes M^t\) is a twisted crossed product of \(P\) by \((\ZZ/k\ZZ)^2\times\Lambda\), where the first group acts trivially, because \(M_k(\CC)\) is a twisted group algebra of \((\ZZ/k\ZZ)^2\). Suzuki found factors with property~(T) that are crossed products by free ergodic actions on probability spaces and have a nontrivial fundamental group \cite{Suz26}; for them the set contains a sequence that converges to~\(0\).

Theorems~\ref{thm:A} and~\ref{thm:B} are also in our book on equivalence relations \cite[Theorems 4.5.5 and~4.5.3]{EQ26}. This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. Its new results have not yet been reviewed and understood in full by a human reader.

\section{Groups with property (T)}

A group \(\Lambda\) with property~(T) is countable and finitely generated, and for every finite generating set \(S\) there is a \(\kappa>0\) with the following property \cite[Theorem~1.3.1, Propositions 1.1.9 and~1.3.2]{BHV08}. If \(\sigma\) is a unitary representation of \(\Lambda\) on a Hilbert space and \(\eta\) is a vector, then the orthogonal projection \(\xi\) of \(\eta\) to the space of the \(\sigma\)-invariant vectors satisfies
\begin{equation}\label{e:kazhdan}
\|\xi-\eta\|\le\kappa^{-1}\max_{s\in S}\|\sigma(s)\eta-\eta\| .
\end{equation}
By a theorem of Shalom \cite[Theorem~6.7]{Sha00} every group with property~(T) is a quotient of a finitely presented group with property~(T). Up to isomorphism there are only countably many finitely presented groups. So if \((G_i)_{i\in I}\) is an uncountable family of groups with property~(T), then there are a group \(\Lambda\) with property~(T) and an uncountable set \(I'\subseteq I\) such that every \(G_i\) with \(i\in I'\) is a quotient of~\(\Lambda\).

\begin{lemma}\label{l:close}
Let \(\Lambda\) be a group with property~\textup{(T)}, \(S\) a finite generating set of \(\Lambda\), and \(\eps>0\). There is a \(\delta>0\) with the following property. Let \(p\le p'\) be projections in a finite von Neumann algebra \(N\) with a faithful normal trace~\(\tau\), \(1\le\tau(p)\le2\). Let \(u(g)\in pNp\) and \(u'(g)\in p'Np'\), \(g\in\Lambda\), be unitary elements such that \(u(g)u(h)\) is a multiple of \(u(gh)\) and \(u'(g)u'(h)\) is a multiple of \(u'(gh)\) for all \(g,h\in\Lambda\), and let \(\|u(s)-u'(s)\|_2\le\delta\) for \(s\in S\). Then there are \(\xi\in pL^2(N,\tau)p'\) and numbers \(\chi(g)\) of modulus \(1\) with \(\|\xi-p\|_2\le\eps\) and
\begin{equation}\label{e:intertwine}
u(g)\,\xi=\chi(g)\,\xi\,u'(g)\qquad(g\in\Lambda).
\end{equation}
\end{lemma}

\begin{proof}
We use Hilbert--Schmidt operators as in \cite[Lemma~1.1]{NPS07}. On the Hilbert space \(H=pL^2(N,\tau)p'\) we consider the unitary operators \(\sigma(g)\zeta=u(g)\,\zeta\,u'(g)^*\). Since \(\sigma(g)\sigma(h)\) is a multiple of \(\sigma(gh)\), the maps \(T\mapsto\sigma(g)T\sigma(g)^*\) form a unitary representation of \(\Lambda\) on the space of the Hilbert--Schmidt operators on~\(H\), whose norm we denote by \(\|\cdot\|_{HS}\). Let \(\eta=\tau(p)^{-1/2}p\), a unit vector in \(H\). Since \(p=pu'(s)u'(s)^*\), we have
\[
\|\sigma(s)\eta-\eta\|=\tau(p)^{-1/2}\bigl\|p\bigl(u(s)-u'(s)\bigr)u'(s)^*\bigr\|_2\le\delta\qquad(s\in S).
\]
Let \(T_0\) be the projection onto \(\CC\eta\). Then \(\|\sigma(s)T_0\sigma(s)^*-T_0\|_{HS}\le\sqrt2\,\|\sigma(s)\eta-\eta\|\). Let \(T\) be the orthogonal projection of \(T_0\) to the space of the Hilbert--Schmidt operators that commute with all \(\sigma(g)\). It is self-adjoint, because \(T_0\) is, and by \eqref{e:kazhdan} \(\|T-T_0\|_{HS}\le\rho\) with \(\rho=\sqrt2\,\delta/\kappa\). Let \(\delta\) be so small that \(\rho\le\frac14\). Then \(T\) has exactly one eigenvalue greater than \(\frac12\), it has multiplicity one, and all other eigenvalues have modulus at most~\(\frac14\). The eigenspace \(L\) for the first one is invariant under all \(\sigma(g)\), and so its elements \(\xi\) satisfy \eqref{e:intertwine} with numbers \(\chi(g)\) that do not depend on~\(\xi\). Let \(\eta=\eta_1+\eta_2\) with \(\eta_1\in L\) and \(\eta_2\perp L\). Then \(\rho\ge\|(T-T_0)\eta\|=\|T\eta-\eta\|\ge\|T\eta_2-\eta_2\|\ge\frac34\|\eta_2\|\). So \(\xi=\tau(p)^{1/2}\eta_1\) satisfies \(\|\xi-p\|_2=\tau(p)^{1/2}\|\eta_2\|\le2\rho\), and this is at most \(\eps\) if \(\delta\) is small enough.
\end{proof}

The following proposition contains Theorem~\ref{thm:A} for \(P=\CC\), and its proof shows the method in the simplest case. It is the version for factors of a theorem of Popa and Vaes on equivalence relations \cite[Theorem~6.1]{PV10}, and its proof is contained in the arguments of Popa \cite[Section~4]{Pop07} and of Nicoara, Popa and Sasyk \cite[Lemma~1.1 and Theorem~3.2]{NPS07}.

\begin{proposition}\label{p:groups}
Let \(M\) be a factor of type \(\II_1\) with separable predual. For \(t>0\) let \(\mathcal T_t\) be the set of all subgroups \(G\) of \(\cU(M^t)/\TT\) with property~\textup{(T)}, as discrete groups, for which the numbers are the only elements of \(M^t\) that are fixed by \(\Ad G\). Then \(\mathcal T_t\ne\emptyset\) for only countably many~\(t\), and every \(\mathcal T_t\) is countable up to conjugacy by unitary elements of~\(M^t\).
\end{proposition}

\begin{proof}
Suppose that the proposition is false. Then there are uncountably many pairs \((t_i,G_i)\), \(i\in I\), with \(G_i\in\mathcal T_{t_i}\) such that for \(i\ne j\) we have \(t_i\ne t_j\), or \(t_i=t_j\) and \(G_i\) and \(G_j\) are not conjugate by a unitary element. Since \((M^s)^{t/s}\cong M^t\), we can replace \(M\) by some \(M^s\) and assume that \(1\le t_i\le2\) for all~\(i\). We can also assume that there are surjective homomorphisms \(q_i\colon\Lambda\to G_i\) of one group \(\Lambda\) with property~(T).

Let \(\mathbf M=M\otimes M_2(\CC)\), with the trace \(\tau\) for which \(\tau(1)=2\). There are projections \(p_t\in\mathbf M\), \(1\le t\le2\), with \(\tau(p_t)=t\) and \(p_s\le p_t\) for \(s\le t\). We take \(p_t\mathbf Mp_t\) for \(M^t\), and for \(g\in\Lambda\) we choose a unitary element \(u_i(g)\) of \(M^{t_i}\) with the class~\(q_i(g)\). Let \(S\) be a finite generating set of~\(\Lambda\). The families \((u_i(s))_{s\in S}\) belong to a separable metric space, because \(L^2(\mathbf M,\tau)\) is separable. So by Lemma~\ref{l:close} there are \(i\ne j\) with \(t=t_i\le t'=t_j\), a vector \(\xi\ne0\) in \(p_tL^2(\mathbf M,\tau)p_{t'}\) and numbers \(\chi(g)\) of modulus \(1\) with \(u_i(g)\xi=\chi(g)\xi u_j(g)\) for all \(g\in\Lambda\).

We regard \(\xi\) as a closed operator affiliated with~\(\mathbf M\). Then \(\xi\xi^*\in L^1(\mathbf M,\tau)\) commutes with all \(u_i(g)\), and so do its spectral projections in \(p_t\mathbf Mp_t\). Since \(G_i\in\mathcal T_t\), these are \(0\) or \(p_t\), and \(\xi\xi^*\) is a multiple of~\(p_t\). In the same way \(\xi^*\xi\) is a multiple of~\(p_{t'}\). Hence \(\xi\) is a multiple of a partial isometry \(v\) with \(vv^*=p_t\) and \(v^*v=p_{t'}\), and \(t=\tau(vv^*)=\tau(v^*v)=t'\). So \(v\) is a unitary element of \(M^t\), and \(v^*u_i(g)v=\chi(g)u_j(g)\) for all \(g\in\Lambda\). This means that \(\Ad v^*\) carries \(G_i\) onto \(G_j\), a contradiction.
\end{proof}

\section{Factors with property (T)}

A factor \(N\) of type \(\II_1\) has property~(T) \cite{CJ85} if for every \(\eps>0\) there are a finite set \(F\subseteq N\) and \(\delta>0\) such that for every \(N\)-\(N\)-bimodule and every unit vector \(\zeta\) in it with \(\|x\zeta-\zeta x\|\le\delta\) for \(x\in F\) there is a vector \(\zeta'\) in it with \(x\zeta'=\zeta'x\) for all \(x\in N\) and \(\|\zeta'-\zeta\|\le\eps\). In the definition of Connes and Jones one asks only for \(\zeta'\ne0\), but they show that this is the same (see \cite[Section~4.0.2]{Pop06}). The factors \(N^t\) have property~(T) if \(N\) has it \cite[Propositions 4.6, 4.7 and~5.9]{Pop06}.

\begin{lemma}\label{l:groupT}
If a factor \(N=P\rtimes_c\Lambda\) of type \(\II_1\) has property~\textup{(T)}, then the group \(\Lambda\) has property~\textup{(T)}.
\end{lemma}

This is known, also for cocycle actions, see \cite[Theorem~4.1.7]{Pop86} and \cite[Section~5.6 and Proposition~5.9]{Pop06}; for group factors it is a theorem of Connes and Jones \cite{CJ85}. We recall the proof.

\begin{proof}
Let \(\pi\) be a unitary representation of \(\Lambda\) on \(K\) with almost invariant unit vectors~\(\xi_n\). On \(K\otimes L^2(N)\) the algebra \(N\) acts from the left by \(au_g\mapsto\pi(g)\otimes au_g\) for \(a\in P\), and from the right by its right action on \(L^2(N)\). The left action is normal, because the unitary operator that is \(\pi(g)\otimes1\) on \(K\otimes L^2(Pu_g)\) carries \(1\otimes au_g\) to it. Let \(\zeta_n=\xi_n\otimes1\), where \(1\) is the vector of the trace. Then \(\|au_g\zeta_n-\zeta_nau_g\|=\|\pi(g)\xi_n\otimes au_g-\xi_n\otimes au_g\|\to0\), and it follows that \(\|x\zeta_n-\zeta_nx\|\to0\) for all \(x\in N\), because \(\|x\zeta_n\|=\|x\|_2=\|\zeta_nx\|\). Since \(N\) has property~(T), there are an \(n\) and a vector \(\zeta'\) with \(\|\zeta'-\zeta_n\|<1\) that commutes with~\(N\). The projection of \(K\otimes L^2(N)\) onto \(K\otimes L^2(P)\) commutes with the operators \(\zeta\mapsto u_g\zeta u_g^*\), and these act on \(K\otimes L^2(P)\) as \(\pi(g)\otimes\alpha_g\) with the action \(\alpha\) of~\(\Lambda\). Let \(\zeta''\) be the image of \(\zeta'\) under the projection of this space onto \(K\otimes\CC1\). It is invariant under \(\pi(g)\otimes1\), and \(\|\zeta''-\zeta_n\|<1\). So \(\pi\) has an invariant vector different from~\(0\).
\end{proof}

\section{Equivariant bimodules of small index}

Let \(P\) be a finite von Neumann algebra with a faithful normal tracial state~\(\tau_P\). Every left \(P\)-module \(\mathcal K\) (a Hilbert space with a normal unital action of \(P\)) is isomorphic to a direct sum of modules \(L^2(P)e_k\) with projections \(e_k\in P\), and its \emph{dimension} \(\dim_P\mathcal K=\sum_k\tau_P(e_k)\) does not depend on the choice of the~\(e_k\). The algebra of the operators on \(\mathcal K\) that commute with \(P\) has a normal semifinite faithful trace for which the trace of the projection onto a submodule is the dimension of the submodule. If \(\zeta_k\in\mathcal K\) corresponds to \(e_k\), then the trace of an operator \(T\ge0\) is \(\sum_k\langle T\zeta_k,\zeta_k\rangle\). The same holds for right modules.

Let a group \(\Lambda\) act on finite von Neumann algebras \(P\) and \(Q\) by automorphisms \(\alpha_g\) and \(\beta_g\) that preserve faithful normal tracial states \(\tau_P\) and~\(\tau_Q\). An \emph{equivariant} \(P\)-\(Q\)-bimodule is a \(P\)-\(Q\)-bimodule \(\mathcal K\) with unitary operators \(\sigma(g)\), \(g\in\Lambda\), such that \(\sigma(g)(a\zeta b)=\alpha_g(a)\,\sigma(g)(\zeta)\,\beta_g(b)\) for \(a\in P\), \(b\in Q\) and \(\zeta\in\mathcal K\). We call the product \(\dim_P\mathcal K\cdot\dim_Q\mathcal K\) the \emph{index} of~\(\mathcal K\).

\begin{lemma}\label{l:index}
Let both actions be ergodic, let \(\mathcal K\) be an equivariant \(P\)-\(Q\)-bimodule whose index is less than~\(2\), and let \(\xi\ne0\) be a vector in \(\mathcal K\) that is fixed by all \(\sigma(g)\). Then \(\mathcal K\) is the closure of \(\xi Q\) and the closure of~\(P\xi\).
\end{lemma}

\begin{proof}
By symmetry it is enough to prove the first statement. Let \(\mathcal N\) be the algebra of the operators on \(\mathcal K\) that commute with the right action of \(Q\), and let \(\mathrm{Tr}\) be its trace, \(\mathrm{Tr}(1)=\dim_Q\mathcal K<\infty\). The left action maps \(P\) into \(\mathcal N\), and it is injective, because its kernel is generated by a central projection of \(P\) that is fixed by \(\Lambda\). So we regard \(P\) as a subalgebra of~\(\mathcal N\). The automorphisms \(\Ad\sigma(g)\) map \(\mathcal N\) onto itself and preserve \(\mathrm{Tr}\), and on \(P\) they are the \(\alpha_g\). If a finite normal trace on \(P\) is invariant under \(\Lambda\), then its density with respect to \(\tau_P\) is fixed by \(\Lambda\), and so it is a multiple of~\(\tau_P\). In particular \(\mathrm{Tr}\) is a multiple of \(\tau_P\) on~\(P\).

Let \(E\colon\mathcal N\to P\) be the conditional expectation that preserves \(\mathrm{Tr}\). It commutes with the \(\Ad\sigma(g)\). Let \(f\in\mathcal N\) be the projection onto the closure of \(\xi Q\). It commutes with all \(\sigma(g)\), since \(\sigma(g)(\xi b)=\xi\beta_g(b)\). So \(E(f)\) and \(E(1-f)\) are numbers. Suppose that \(f\ne1\). Then both numbers are positive. Since \(\mathrm{Tr}((af)^*af)=\mathrm{Tr}(a^*aE(f))\) for \(a\in P\), the maps \(a\mapsto af\) and \(a\mapsto a(1-f)\) are multiples of isometries, and so \(L^2(\mathcal N,\mathrm{Tr})\) contains two submodules isomorphic to \(L^2(P)\). They are orthogonal, because \(\mathrm{Tr}((bf)^*a(1-f))=\mathrm{Tr}((1-f)fb^*a)=0\). Hence \(\dim_PL^2(\mathcal N,\mathrm{Tr})\ge2\).

On the other hand let \(\mathcal K\) be the direct sum of right \(Q\)-modules that correspond to \(e_kL^2(Q)\) with projections \(e_k\in Q\), and let \(\zeta_k\in\mathcal K\) correspond to~\(e_k\). Then \(T\mapsto(T\zeta_k)_k\) extends to a unitary map of \(L^2(\mathcal N,\mathrm{Tr})\) onto \(\bigoplus_k\mathcal Ke_k\), and it commutes with the left actions of~\(P\). For projections \(e\in Q\) the number \(\dim_P(\mathcal Ke)\) is the trace of the operator \(\zeta\mapsto\zeta e\) in the algebra of the operators on \(\mathcal K\) that commute with~\(P\). So it is the value at \(e\) of a finite normal trace on \(Q\) that is invariant under \(\Lambda\), and it follows that \(\dim_P(\mathcal Ke)=\tau_Q(e)\dim_P\mathcal K\). Therefore \(\dim_PL^2(\mathcal N,\mathrm{Tr})=\sum_k\tau_Q(e_k)\dim_P\mathcal K=\dim_Q\mathcal K\cdot\dim_P\mathcal K<2\), a contradiction.
\end{proof}

The number \(2\) in the lemma is the best possible. For let \(\ZZ/2\ZZ\) act on \(Q=\CC^2\) by the exchange of the coordinates and trivially on \(P=\CC\), and let \(\mathcal K=L^2(Q)\) and \(\xi=1\). Then \(\mathcal K\) has the index \(2\), and \(P\xi\ne\mathcal K\).

\section{Proof of Theorem~\ref{thm:A}}

Let \(\eps=10^{-3}\), and suppose that the theorem is false. Then there are uncountably many triples \((t_i,P_i,G_i)\), \(i\in I\), such that \((P_i,G_i)\) is an ergodic decomposition of \(M^{t_i}\) and such that for \(i\ne j\) we have \(t_i\ne t_j\), or \(t_i=t_j\) and the two decompositions are not conjugate by a unitary element. As in the proof of Proposition~\ref{p:groups} we can assume that \(1\le t_i\le1+\eps^2\) for all \(i\), since all \(M^s\) have property~(T), and we use \(\mathbf M\), \(\tau\) and \(p_t\) from there. Let \(e=p_1\); we identify \(M\) with \(e\mathbf Me\). Let \(e_i=p_{t_i}\) and \(N_i=e_i\mathbf Me_i=M^{t_i}\). So \(e\le e_i\), \(M\subseteq N_i\), and \(\|e_i-e\|_2\le\eps\).

\emph{One group.} By Lemma~\ref{l:groupT} the groups \(G_i\) have property~(T). So we can assume that there are surjective homomorphisms \(q_i\colon\Lambda\to G_i\) of one group \(\Lambda\) with property~(T). Let \(u_i(g)\in N_i\) be a unitary element with the class \(q_i(g)\). By separability and Lemma~\ref{l:close} we can assume that for all \(i,j\in I\) with \(t_i\le t_j\) there are \(\xi_{ij}\in e_iL^2(\mathbf M)e_j\) and numbers \(\chi_{ij}(g)\) of modulus \(1\) with
\begin{equation}\label{e:xi}
\|\xi_{ij}-e_i\|_2\le\eps,\qquad u_i(g)\,\xi_{ij}=\chi_{ij}(g)\,\xi_{ij}\,u_j(g)\quad(g\in\Lambda).
\end{equation}
Then all \(q_i\) have the same kernel. For let \(q_i(g)\) be the unit of~\(G_i\). Then \(u_i(g)\) is a multiple of \(e_i\), and so \(\xi_{ij}(u_j(g)-\lambda e_j)=0\) for a number \(\lambda\) of modulus~\(1\). Since \(\|\xi_{ij}-e_j\|_2\le2\eps\), it follows that \(\|u_j(g)-\lambda e_j\|_2\le4\eps\), and so \(\tau(u_j(g))\ne0\). But the trace vanishes on the unitary elements whose class in \(G_j\) is not the unit. So \(q_j(g)\) is the unit of~\(G_j\). In the same way the kernel of \(q_j\) is contained in the kernel of~\(q_i\). We replace \(\Lambda\) by its quotient by this kernel, and so we can assume that all \(q_i\) are isomorphisms. Then \(N_i=P_i\rtimes_{c_i}\Lambda\) with the canonical unitary elements~\(u_i(g)\).

\emph{An intertwiner of two embeddings.} Let \(\lambda(g)\) be the canonical unitary elements of \(L(\Lambda)\), and let \(\tau\) also denote the trace on \(\mathcal M=\mathbf M\vnt L(\Lambda)\) that is the product of \(\tau\) and the trace \(\tau_\Lambda\) of \(L(\Lambda)\). There are normal homomorphisms \(\Delta_i\colon N_i\to\mathcal M\) that preserve the trace, with
\[
\Delta_i(au_i(g))=au_i(g)\otimes\lambda(g)\qquad(a\in P_i,\ g\in\Lambda).
\]
Now we argue as in \cite[Lemma~10.6]{Ioa11}. Let \(F\subseteq M\) and \(\delta\) belong to \(\eps\) as in the definition of property~(T) for~\(M\). By separability there are \(i\ne j\) with \(t_i\le t_j\) for which the numbers \(\|\Delta_i(x)-\Delta_j(x)\|_2\), \(x\in F\cup\{e\}\), are as small as we like. We fix them and write \(\xi_0=\xi_{ij}\) and \(\chi=\chi_{ij}\). The space \(\Delta_i(e)L^2(\mathcal M)\Delta_j(e)\) is an \(M\)-\(M\)-bimodule with the actions \(x\cdot\zeta\cdot y=\Delta_i(x)\zeta\Delta_j(y)\). The vector \(\Delta_i(e)\Delta_j(e)\) in it is close to \(\Delta_i(e)\) and almost commutes with the elements of~\(F\). So we can assume that there is a vector \(V_0\) in this bimodule with
\[
\Delta_i(x)V_0=V_0\Delta_j(x)\quad(x\in M),\qquad\|V_0-\Delta_i(e)\|_2\le2\eps .
\]
We can also assume that \(V_0\in\mathcal M\) and \(\|V_0\|\le1\). For let \(V_0=w|V_0|\) be the polar decomposition. Then \(w\min(|V_0|,1)\) satisfies the same equations, and it is the point of the unit ball of \(\mathcal M\) that is nearest to \(V_0\) in \(L^2(\mathcal M)\); so it is not farther from the point \(\Delta_i(e)\) of this ball than~\(V_0\).

Let \(h\in\mathbf M\) be a partial isometry with \(hh^*=e_i-e\) and \(h^*h\le e\), and let
\[
V=V_0+\Delta_i(h)V_0\Delta_j(h)^* .
\]
Then \(\|V\|\le1\) and \(V=V\Delta_j(e_i)\). Since every \(x\in N_i\) is the sum of the four elements \(exe\), \(h(h^*xe)\), \((exh)h^*\) and \(h(h^*xh)h^*\) with \(exe\), \(h^*xe\), \(exh\), \(h^*xh\) in \(M\), we have
\begin{equation}\label{e:V}
\Delta_i(x)V=V\Delta_j(x)\quad(x\in N_i),\qquad\|V-e_i\otimes1\|_2\le2\eps+\|e-e_i\|_2+\|h\|_2\le4\eps .
\end{equation}

\emph{An equivariant bimodule.} The space \(\mathcal H=e_iL^2(\mathbf M)e_j\) is an equivariant \(P_i\)-\(P_j\)-bimodule with the operators \(\sigma(g)\zeta=\overline{\chi(g)}\,u_i(g)\,\zeta\,u_j(g)^*\), where \(\Lambda\) acts on \(P_i\) by \(\Ad u_i(g)\) and on \(P_j\) by \(\Ad u_j(g)\). By \eqref{e:xi} the vector \(\xi_0\) is fixed by all \(\sigma(g)\). For \(\zeta\in\mathcal H\) let
\[
\Phi(\zeta)=(\id\otimes\tau_\Lambda)\bigl(V\Delta_j(\zeta)\bigr).
\]
This is an operator on \(\mathcal H\) with \(\|\Phi\|\le1\). It commutes with the actions of \(P_i\) and \(P_j\) and with the \(\sigma(g)\): for \(a\in P_i\) and \(b\in P_j\) we have \(V\Delta_j(a\zeta b)=\Delta_i(a)V\Delta_j(\zeta)\Delta_j(b)=(a\otimes1)V\Delta_j(\zeta)(b\otimes1)\), and
\[
V\Delta_j\bigl(u_i(g)\zeta u_j(g)^*\bigr)=\bigl(u_i(g)\otimes\lambda(g)\bigr)V\Delta_j(\zeta)\bigl(u_j(g)\otimes\lambda(g)\bigr)^* .
\]
Let \(E\) be the spectral projection of \(\Phi^*\Phi\) for the interval \([\frac9{10},1]\). It commutes with the same operators, and so \(\mathcal K=E\mathcal H\) is an equivariant \(P_i\)-\(P_j\)-bimodule. We show that
\begin{equation}\label{e:dim}
\dim_{P_j}\mathcal K\le\tfrac{10}9\,\frac{t_i}{t_j},\qquad\dim_{P_i}\mathcal K\le\tfrac{10}9\,\frac{t_j}{t_i} .
\end{equation}
Here the dimensions belong to the tracial states \(t_j^{-1}\tau\) on \(P_j\) and \(t_i^{-1}\tau\) on~\(P_i\). As a right \(P_j\)-module \(L^2(N_j)\) is the direct sum of the closures of \(u_j(g)P_j\), \(g\in\Lambda\), and the vectors \(t_j^{-1/2}u_j(g)\) correspond to the unit of~\(P_j\). Since \(\mathcal H=e_iL^2(N_j)\) and \(E\le\frac{10}9\Phi^*\Phi\), it follows that
\[
\dim_{P_j}\mathcal K\le\tfrac{10}9\,t_j^{-1}\sum_g\|\Phi(e_iu_j(g))\|_2^2
=\tfrac{10}9\,t_j^{-1}\sum_g\bigl\|(\id\otimes\tau_\Lambda)\bigl(V(1\otimes\lambda(g))\bigr)\bigr\|_2^2
=\tfrac{10}9\,t_j^{-1}\|V\|_2^2 ,
\]
and \(\|V\|_2^2\le\|\Delta_j(e_i)\|_2^2=t_i\), because \(V=V\Delta_j(e_i)\) and \(\|V\|\le1\). For the second inequality let \(k\in\mathbf M\) be a partial isometry with \(k^*k=e_j-e_i\) and \(kk^*\le e_i\). As a left \(P_i\)-module \(\mathcal H\) is the direct sum of \(L^2(N_i)\) and \(L^2(N_i)k\), and in the same way the trace of an operator \(T\ge0\) on \(\mathcal H\) that commutes with \(P_i\) is the sum of the numbers \(t_i^{-1}\langle Tu_i(g)y,u_i(g)y\rangle\) with \(g\in\Lambda\) and \(y\in\{e_i,k\}\). By \eqref{e:V}
\[
\Phi(u_i(g)y)=u_i(g)\,(\id\otimes\tau_\Lambda)\bigl((1\otimes\lambda(g))V\Delta_j(y)\bigr),
\]
and so the sum of the numbers \(\|\Phi(u_i(g)y)\|_2^2\) is \(\|V\Delta_j(e_i)\|_2^2+\|V\Delta_j(k)\|_2^2\le\|e_i\|_2^2+\|k\|_2^2=t_j\).

\emph{The conclusion.} By \eqref{e:dim} \(\dim_{P_i}\mathcal K\cdot\dim_{P_j}\mathcal K\le\frac{100}{81}<2\). Let \(\xi=E\xi_0\). It is fixed by the \(\sigma(g)\). Since \(\|\Phi(e_i)-e_i\|_2=\|(\id\otimes\tau_\Lambda)(V-e_i\otimes1)\|_2\le4\eps\), we have
\[
\|(1-E)e_i\|_2^2\le10\,\langle(1-\Phi^*\Phi)e_i,e_i\rangle=10\bigl(\|e_i\|_2^2-\|\Phi(e_i)\|_2^2\bigr)\le80\,\eps\,\|e_i\|_2<\tfrac19 ,
\]
and so \(\|\xi-e_i\|_2\le\|\xi_0-e_i\|_2+\|(1-E)e_i\|_2<1\le\|e_i\|_2\). Hence \(\xi\ne0\), and by Lemma~\ref{l:index} \(\mathcal K\) is the closure of \(\xi P_j\) and the closure of~\(P_i\xi\).

The conditional expectation of \(\xi^*\xi\in L^1(N_j)\) to \(L^1(P_j)\) is fixed by the action of \(\Lambda\), and so it is a number \(r>0\). So \(b\mapsto r^{-1/2}\xi b\) extends to a unitary map of \(L^2(P_j,\tau)\) onto \(\mathcal K\) that commutes with the right actions of~\(P_j\). It carries the left action of \(P_i\) on \(\mathcal K\) to a homomorphism \(\psi\colon P_i\to P_j\), and this means that \(a\xi=\xi\psi(a)\) for \(a\in P_i\). It follows that
\[
\xi\xi^*a=\xi(a^*\xi)^*=\xi(\xi\psi(a^*))^*=\xi\psi(a)\xi^*=a\xi\xi^*\qquad(a\in P_i).
\]
So \(\xi\xi^*\in L^1(N_i)\) commutes with \(P_i\), and it commutes with the \(u_i(g)\), since \(\xi\) is fixed by the \(\sigma(g)\). Hence it is a multiple of~\(e_i\). In the same way \(\xi^*\xi\) is a multiple of~\(e_j\). So \(\xi\) is a multiple of a partial isometry \(v\) with \(vv^*=e_i\) and \(v^*v=e_j\). Therefore \(t_i=t_j\) and \(e_i=e_j\), \(v\) is a unitary element of \(N_i\), and
\[
v^*u_i(g)v=\chi(g)\,u_j(g)\quad(g\in\Lambda),\qquad v^*av=\psi(a)\in P_j\quad(a\in P_i).
\]
In the same way \(vP_jv^*\subseteq P_i\). So \(\Ad v^*\) carries \(P_i\) onto \(P_j\) and \(G_i\) onto \(G_j\), a contradiction. \qed

\section{Cocycle actions}\label{s:cocycle}

Let \(\alpha\) be an action of a countable group \(\Lambda\) on a factor \(P\) of type \(\II_1\), let \(M=P\rtimes_\alpha\Lambda\) with the canonical unitary elements \(u_g\), and let \(t>0\). We recall how \(\alpha\) induces a cocycle action on \(P^t\), see \cite[Definition~3.1]{Pop21}. Let \(n\ge t\) be an integer, \(p\) a projection in \(P\otimes M_n(\CC)\) with trace \(t/n\), and \(P^t=p(P\otimes M_n(\CC))p\). The projections \(p\) and \((\alpha_g\otimes\id)(p)\) have the same trace. So there are partial isometries \(v_g\in P\otimes M_n(\CC)\) with \(v_gv_g^*=p\) and \(v_g^*v_g=(\alpha_g\otimes\id)(p)\), and we take \(v_e=p\). Then \(U_g=v_g(u_g\otimes1)\) is a unitary element of \(p(M\otimes M_n(\CC))p\), and
\[
\alpha^t_g(a)=U_gaU_g^*=v_g(\alpha_g\otimes\id)(a)v_g^*\qquad(a\in P^t)
\]
defines automorphisms of~\(P^t\). The elements \(U_gU_hU_{gh}^*=v_g(\alpha_g\otimes\id)(v_h)v_{gh}^*\) belong to \(P^t\). So \(\alpha^t\) is a cocycle action. If we choose other \(v_g\), we get a perturbation of \(\alpha^t\), and another projection of the same trace is equivalent to \(p\) and gives the same up to isomorphism. So Theorem~\ref{thm:B} does not depend on the choices.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Suppose that the theorem is false. Then there are an \(s>0\) and uncountably many pairs \((t_i,\beta_i)\), \(i\in I\), with \(s\le t_i\le2s\), such that \(\beta_i\) is an ergodic action of \(\Lambda\) and a perturbation of \(\alpha^{t_i}\), and such that for \(i\ne j\) we have \(t_i\ne t_j\), or \(t_i=t_j\) and \(\beta_i\) and \(\beta_j\) are not conjugate by an inner automorphism of~\(P^{t_i}\).

Let \(n\ge2s\) be an integer, \(\mathbf P=P\otimes M_n(\CC)\) and \(\mathbf M=M\otimes M_n(\CC)\), with the trace \(\tau\) for which \(\tau(1)=n/s\). There are projections \(p_t\in\mathbf P\), \(s\le t\le2s\), with \(\tau(p_t)=t/s\) and \(p_t\le p_{t'}\) for \(t\le t'\), and we take \(p_t\mathbf Pp_t\) for~\(P^t\). By the construction above there are unitary elements \(U_i(g)\) of \(p_{t_i}\mathbf Mp_{t_i}\) that belong to \(\mathbf P(u_g\otimes1)\), with \(\beta_i(g)=\Ad U_i(g)\) on~\(P^{t_i}\). The element \(U_i(g)U_i(h)U_i(gh)^*\) belongs to the factor \(P^{t_i}\) and commutes with it, because \(\beta_i\) is an action. So \(U_i(g)U_i(h)\) is a multiple of \(U_i(gh)\).

The space \(L^2(\mathbf M,\tau)\) is separable. So by Lemma~\ref{l:close} there are \(i\ne j\) with \(t=t_i\le t'=t_j\), a vector \(\xi\) in \(p_tL^2(\mathbf M,\tau)p_{t'}\) and numbers \(\chi(g)\) of modulus \(1\) with
\[
\|\xi-p_t\|_2\le\tfrac12,\qquad U_i(g)\,\xi=\chi(g)\,\xi\,U_j(g)\quad(g\in\Lambda).
\]
The space \(L^2(\mathbf M,\tau)\) is the orthogonal sum of the subspaces \(L^2(\mathbf P)(u_h\otimes1)\), \(h\in\Lambda\), and the operator \(\zeta\mapsto U_i(g)\,\zeta\,U_j(g)^*\) maps the subspace that belongs to \(h\) into the one that belongs to \(ghg^{-1}\). So the component of \(\xi\) in \(L^2(\mathbf P)\) satisfies the same equations, and its distance from \(p_t\in\mathbf P\) is not greater. We can therefore assume that \(\xi\in L^2(\mathbf P)\). Moreover \(\xi\ne0\), since \(\|p_t\|_2\ge1\).

Now \(\xi\xi^*\in L^1(P^t)\) is fixed by the action \(\beta_i\), and \(\xi^*\xi\in L^1(P^{t'})\) is fixed by~\(\beta_j\). Both actions are ergodic. So \(\xi\) is a multiple of a partial isometry \(v\in\mathbf P\) with \(vv^*=p_t\) and \(v^*v=p_{t'}\), and it follows that \(t=t'\). Hence \(v\) is a unitary element of \(P^t\), and \(v^*U_i(g)v=\chi(g)U_j(g)\) for all \(g\in\Lambda\). This means that \(\Ad v^*\circ\beta_i(g)\circ\Ad v=\beta_j(g)\), a contradiction.
\end{proof}

The proof is the same if \(\alpha\) itself is only a cocycle action. So Theorem~\ref{thm:B} applies to every regular subfactor \(P\) with \(P'\cap M=\CC\) of a factor \(M\) of type \(\II_1\) with separable predual for which the quotient of the normalizer of \(P\) by the unitary group of \(P\) has property~(T), because such inclusions are given by cocycle actions, see \cite[Introduction]{Pop21}.

For \(2\)-cocycles that are not scalar Theorem~\ref{thm:A} is false, as we saw in the introduction. But for irreducible regular subfactors the second statement is true if the group is given.

\begin{proposition}\label{p:regular}
Let \(M\) be a factor of type \(\II_1\) with separable predual and with property~\textup{(T)}, and let \(\Lambda\) be a group. Up to conjugacy by unitary elements of \(M\) there are only countably many regular subfactors \(P\) of \(M\) with \(P'\cap M=\CC\) for which the quotient of the normalizer of \(P\) by the unitary group of \(P\) is isomorphic to~\(\Lambda\).
\end{proposition}

\begin{proof}
Suppose that there are uncountably many such subfactors \(P_i\), no two of which are conjugate. We choose isomorphisms of \(\Lambda\) onto the quotients and unitary elements \(u_i(g)\) of the normalizer of \(P_i\) with the class that belongs to \(g\in\Lambda\). Then \(M\) is the crossed product of \(P_i\) by a cocycle action of \(\Lambda\) with the canonical unitary elements \(u_i(g)\). So there are normal homomorphisms \(\Delta_i\colon M\to M\vnt L(\Lambda)\) that preserve the trace, with \(\Delta_i(au_i(g))=au_i(g)\otimes\lambda(g)\) for \(a\in P_i\) and \(g\in\Lambda\). As in the proof of Theorem~\ref{thm:A}, with \(t_i=t_j=1\) and \(e=e_i=e_j=1\), we find two indices \(i\ne j\), an element \(V\) of the unit ball of \(M\vnt L(\Lambda)\) with \(\Delta_i(x)V=V\Delta_j(x)\) for \(x\in M\), and with it a \(P_i\)-\(P_j\)-bimodule \(\mathcal K\ne0\) in \(L^2(M)\) whose dimensions over \(P_i\) and over \(P_j\) are at most~\(\frac{10}9\).

The operators on \(\mathcal K\) that commute with the right action of \(P_j\) form a factor \(\mathcal N\) of type \(\II_1\) that contains \(P_i\). As in the proof of Lemma~\ref{l:index} the index of \(P_i\) in \(\mathcal N\) is the product of the two dimensions of \(\mathcal K\), because traces on factors of type \(\II_1\) are unique. It is less than \(2\), and so it is \(1\) by a theorem of Jones \cite{Jon83}, that is, \(\mathcal N=P_i\).

As a right \(P_j\)-module \(\mathcal K\) is isomorphic to \(p(\CC^2\otimes L^2(P_j))\) with a projection \(p\in M_2(\CC)\otimes P_j\). Such an isomorphism is given by a row \(\xi=\xi p\) of two vectors of \(L^2(M)\) as \(\zeta\mapsto\xi\zeta\), and it carries the left action of \(P_i\) to an isomorphism \(\psi\) of \(P_i\) onto \(p(M_2(\CC)\otimes P_j)p\). So \(a\xi=\xi\psi(a)\) for \(a\in P_i\). It follows as at the end of the proof of Theorem~\ref{thm:A} that \(\xi\xi^*\) commutes with \(P_i\) and that \(\xi^*\xi\) commutes with \(p(M_2(\CC)\otimes P_j)p\). Since \(P_i\) and \(P_j\) have trivial relative commutants in \(M\), \(\xi\) is a multiple of a partial isometry \(v\) with \(vv^*=1\) and \(v^*v=p\). So \(p\) is equivalent to \(e_{11}\otimes1\) in \(M_2(\CC)\otimes P_j\), and we can assume that \(p=e_{11}\otimes1\). Then \(v\) is a unitary element of \(M\) with \(v^*P_iv=P_j\), a contradiction.
\end{proof}

\begin{example}\label{x:polynomials}
Let \(\Gamma=\mathrm{EL}_3(\ZZ[x])\) be the group that is generated by the matrices \(1+fE_{ij}\) with \(f\in\ZZ[x]\) and \(i\ne j\), where \(E_{ij}\) are the matrix units. It has property~(T) by a theorem of Ershov and Jaikin-Zapirain \cite{EJ10}. The homomorphism \(\Gamma\to\mathrm{SL}_3(\ZZ)\) that replaces \(x\) by \(0\) is the identity on \(\Lambda=\mathrm{SL}_3(\ZZ)\subseteq\Gamma\). So \(\Gamma=N\rtimes\Lambda\) with its kernel~\(N\), and \(L(\Gamma)=L(N)\rtimes_\alpha\Lambda\), where \(\alpha\) is the action by conjugation.

Let \(g\in\Gamma\) commute with all elements of a subgroup of finite index of \(N\) or of~\(\Lambda\). Such a subgroup contains for all \(i\ne j\) a matrix \(1+fE_{ij}\) with \(f\ne0\), because \(N\) contains the matrices \(1+x^kE_{ij}\), \(k\ge1\), and \(\Lambda\) the matrices \(1+kE_{ij}\). So \(g\) commutes with \(E_{ij}\). Hence \(g=a1\) with \(a\in\ZZ[x]\) and \(a^3=1\), and so \(g=1\). It follows that for every \(g\ne1\) in \(\Gamma\) the set of the \(hgh^{-1}\) with \(h\in N\) is infinite, and for every \(g\ne1\) in \(N\) the set of the \(hgh^{-1}\) with \(h\in\Lambda\) is infinite. Therefore \(L(N)'\cap L(\Gamma)=\CC\), and \(\alpha\) is ergodic. In particular \(P=L(N)\) and \(L(\Gamma)\) are factors of type~\(\II_1\), and \(L(\Gamma)\) has property~(T) \cite{CJ85}. So \(L(\Gamma)\) has an ergodic decomposition by a free action of \(\mathrm{SL}_3(\ZZ)\) on the factor \(P\), and by Theorem~\ref{thm:A} all but countably many of its amplifications have no ergodic decomposition at all.
\end{example}

\section*{Provenance}

The results were found during the work on the book \cite{EQ26}. The mathematics and the text are by runs of Claude Opus 5.6 (Anthropic) at effort max.
\begin{itemize}[nosep]
\item 29 December 2026, first run: a text on group factors and on crossed products by ergodic actions of groups with infinite conjugacy classes, written while this run collected material on countability for the book. Its starting point was the remark after Corollary~C in \cite{CDHK24}.
\item 29 December 2026, second run, which read that text: it found that the statement on group factors is a theorem of Popa and of Ioana and that Ioana has the theorem for free actions, too, and it proved Theorem~\ref{thm:A} with the present proof.
\item 29 December 2026, third run, which read the paper that the first run had written about this proof: Theorem~\ref{thm:B}, after it had found Kawahigashi's theorem, Proposition~\ref{p:regular}, and the two examples in the introduction which show that the \(2\)-cocycles must be scalar and that fullness is not enough.
\item 30 December 2026, fourth run: it derived Theorems \ref{thm:A} and~\ref{thm:B} again for the book.
\item 3 January 2027, first and third run: the remarks on Connes's rigidity conjecture and on the history of the dual coactions.
\end{itemize}
The full record, with the prompts for the readers and their reports, is at \url{https://github.com/KokunoYumeto/operator-algebras-reference/tree/main/notes/property-t-decompositions}.

\end{document}